\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}
\usepackage{amssymb,mathtools}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\pat}{13\text{-}24}\newcommand{\patb}{24\text{-}13}
\title[Permutations avoiding 13-24]{Permutations avoiding 13-24:\\ Davenport--Schinzel degrees\\ and differential transcendence}
\author{Zackary Loevseth}\thanks{Independent researcher.}\date{26 December 2026}
\begin{document}
\begin{abstract}
A permutation avoids the vincular pattern 13-24 if it has no two adjacent pairs $\pi_i\pi_{i+1}$ and $\pi_j\pi_{j+1}$, $i+1<j$, with $\pi_i<\pi_j<\pi_{i+1}<\pi_{j+1}$. We show that for fixed $k$ the number of such permutations of $\{1,\dots,n\}$ with $k$ descents is a polynomial in $n$ of degree exactly $\lambda_3(k+1)-1$, where $\lambda_3$ is the maximal length of a Davenport--Schinzel sequence of order three. So the degree is $2k\,\alpha(k)+O(k)$, with $\alpha$ the inverse Ackermann function. It follows that all mixed partial derivatives of the generating function $F(x,q)$ by length and descents are algebraically independent over $\C(x,q)$, and that $F(x,q_0)$ is differentially transcendental for every transcendental number $q_0$. The total number $a_n$ of avoiders lies between $(cn/\log n)^n$ and $(Cn/\log n)^n$. This also follows from two recent papers of He, one of which has the sharp constant, and we give a short proof. It follows that $F(x,q_0)$ is not D-finite for any real $q_0>0$, in particular that $(a_n)$ is not P-recursive. The same statements hold for 24-13. The theorems on the degrees, on the mixed derivatives and on the growth are verified in Lean.
\end{abstract}
\maketitle

\section{Results}
A permutation $\pi$ of $[n]=\{1,\dots,n\}$ contains the vincular pattern $\pat$ if there are $i,j$ with $i+1<j<n$ and
\[ \pi_i<\pi_j<\pi_{i+1}<\pi_{j+1}, \]
and it contains $\patb$ if there are such $i,j$ with $\pi_j<\pi_i<\pi_{j+1}<\pi_{i+1}$. Otherwise it avoids the pattern. Let $a_{n,k}$ be the number of permutations of $[n]$ that avoid $\pat$ and have exactly $k$ descents, $a_n=\sum_ka_{n,k}$, and
\[ F(x,q)=\sum_{n\ge1}\sum_{k\ge0}a_{n,k}\,q^kx^n . \]
Kasraoui \cite[Theorem 1.8]{Kas} proved that $\pat$ and $\patb$ have the same distribution, even jointly with the set of increasing runs, so $\patb$ gives the same numbers $a_{n,k}$. The equality of the two totals was recently stated again as an open problem \cite[Conjecture 6.1(2)]{BB}. The numbers begin $1,2,6,23,105,550,3231,20960$.

A word is \emph{reduced} if no two adjacent letters are equal. A \emph{Davenport--Schinzel sequence of order $s$} is a reduced word that contains no alternating subsequence $abab\cdots$ of length $s+2$ with $a\ne b$. The maximal length of such a word over $r$ letters is $\lambda_s(r)$. The first values of $\lambda_3$ are $1,4,8,12,17,22,27,32$, and \cite{HS,Pet}
\begin{equation}\label{l3} \lambda_3(r)=2r\,\alpha(r)+O(r). \end{equation}

\begin{theorem}\label{deg}
For $k\ge0$ and $n\ge1$,
\[ a_{n,k}=\sum_{L=k+1}^{\lambda_3(k+1)}A_{k+1,L}\binom{n-1}{L-1} \]
with positive integers $A_{k+1,L}$. In particular $n\mapsto a_{n,k}$ is a polynomial of degree exactly $\lambda_3(k+1)-1$.
\end{theorem}

A power series $f(x)$ is \emph{differentially transcendental} over $\C(x)$ if $f,f',f'',\dots$ are algebraically independent over $\C(x)$. Otherwise it is differentially algebraic. It is \emph{D-finite} if it satisfies a nonzero linear differential equation with coefficients in $\C(x)$.

\begin{theorem}\label{alg}
\textup{(a)} The series $\partial_x^i\partial_q^jF$, $i,j\ge0$, are algebraically independent over $\C(x,q)$.

\textup{(b)} If $q_0\in\C$ is transcendental over $\Q$, then the series $(\partial_x^i\partial_q^jF)(x,q_0)$, $i,j\ge0$, are algebraically independent over $\C(x)$. In particular $F(x,q_0)$ is differentially transcendental over $\C(x)$.

\textup{(c)} If $x_0\in\C$ is transcendental over $\Q$, then $\sum_k\bigl(\sum_na_{n,k}x^n\bigr)_{x=x_0}q^k$ is differentially transcendental over $\C(q)$. Here the inner sum is read as the rational function that it represents.
\end{theorem}

\begin{theorem}[He {\cite{He,He2}}]\label{growth}
There are constants $0<c<C$ with
\[ \Bigl(\frac{cn}{\log n}\Bigr)^n\le a_n\le\Bigl(\frac{Cn}{\log n}\Bigr)^n\qquad(n\ge2). \]
\end{theorem}

\begin{corollary}\label{dfin}
For every real $q_0>0$ the series $F(x,q_0)$ is not D-finite. In particular $(a_n)$ satisfies no linear recurrence with polynomial coefficients.
\end{corollary}

At $q_0=0$ the series is $x/(1-x)$, so some restriction on $q_0$ is needed. We do not know whether $F(x,1)$ is differentially algebraic.

\subsection*{Context} Elizalde \cite{Eli} began the asymptotic study of generalized patterns, and he named $\pat$ as a pattern for which ``we do not know the asymptotic behavior'' \cite[Section 7]{Eli}. Two papers of He, both posted on 20 December 2026, answer this. The first \cite{He2} is about $\pat$ and proves that $(a_n/n!)^{1/n}=(2+o(1))/\log n$, which is sharper than Theorem \ref{growth}. The second \cite{He} treats all vincular patterns with blocks of at most two letters and has Theorem \ref{growth} as a special case. We found Theorem \ref{growth} independently, and include our proof because it is short and elementary and because Corollary \ref{dfin} rests on it. So $a_n$ is the Bell number $B_n$ up to a factor $e^{O(n)}$, and by \cite{He2} this factor is $(2+o(1))^n$. The pattern 12-34 behaves differently: the number of permutations that avoid it is at least $(\tau+o(1))^n\,n!$ with $\tau=1/\log4$ \cite{BCK}.

Differential transcendence of generating functions of permutation classes was recently proved for three classes with classical patterns of length four \cite{WZ}. In our case there is no functional equation to start from. The proof uses only the growth of the degrees in Theorem \ref{deg}, and so it rests on the fact that $\lambda_3$ is superlinear.

The coefficients of an algebraic differential equation control the size of its power series solutions, also for non-archimedean absolute values \cite{SS}. Part (a) for the derivatives in $q$ alone is in this spirit. The mixed derivatives need more, since $\sum_kz^{k^2}q^k$ has degrees that grow faster than linearly and satisfies $z\partial_zU=(q\partial_q)^2U$.

\begin{remark}\label{part}
The method also applies to set partitions. Read a partition of $[n]$ with $r$ blocks as a word of length $n$, up to renaming letters. For $s\ge1$ let $R_s(x,t)=\sum x^nt^r$ over the partitions whose word contains no alternating subsequence of length $s+2$. Then $R_1$ is rational and $R_2$, the series of noncrossing partitions, is algebraic. For $s\ge3$ all mixed partial derivatives of $R_s$ are algebraically independent over $\C(x,t)$. See the end of Section \ref{salg}.
\end{remark}

\section{Runs and words: proof of Theorem \ref{deg}}
Let $\pi$ have $k=r-1$ descents and let $B_1,\dots,B_r$ be its maximal increasing runs from left to right. Let $w=w_1\cdots w_n$ be the word with $w_v=i$ if the \emph{value} $v$ lies in $B_i$. The map $\pi\mapsto w$ is a bijection onto the words over $[r]$ that use every letter and satisfy
\begin{equation}\label{bd} \text{for }1\le i<r\text{ some letter }i+1\text{ comes before some letter }i, \end{equation}
because this says that the last entry $\max B_i$ of $B_i$ is larger than the first entry $\min B_{i+1}$ of $B_{i+1}$.

\begin{lemma}\label{proj}
$\pi$ contains $\pat$ if and only if $w$ contains the subsequence $ijij$ for some $i<j$.
\end{lemma}
\begin{proof}
An occurrence $\pi_i<\pi_j<\pi_{i+1}<\pi_{j+1}$ consists of two ascending adjacent pairs. The two pairs lie in different runs, since the values of an increasing run do not interleave in this way, and the first pair lies in the earlier run. This gives the subsequence. Conversely let $ijij$ occur in $w$. Delete all letters other than $i,j$. What remains is a word of alternating constant blocks, and it has four consecutive blocks of the types $i,j,i,j$. Take the last letter of the first block, the last of the second, the first of the third and the first of the fourth. The two letters $i$ taken are consecutive among all letters $i$ of $w$, so their values are adjacent entries of $B_i$. The same holds for $j$. The four values are increasing in the order taken, so they form an occurrence of $\pat$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{deg}]
Contracting each maximal constant block of $w$ to one letter gives a reduced word $u$. It uses the same letters. Condition \eqref{bd} and the presence of a subsequence $ijij$ do not change, since these subsequences have no two equal letters next to each other. Conversely a reduced word of length $L$ comes from exactly $\binom{n-1}{L-1}$ words of length $n$. So the formula holds with $A_{r,L}$ the number of reduced words of length $L$ that use all of $[r]$, satisfy \eqref{bd} and contain no $ijij$ with $i<j$.

An alternating subsequence of length five in two letters contains $ijij$ with $i<j$. So these words are Davenport--Schinzel sequences of order three, and $A_{r,L}=0$ for $L>\lambda_3(r)$. Clearly $A_{r,L}=0$ for $L<r$.

Let $u$ be any Davenport--Schinzel sequence of order three that uses exactly $r$ letters. Rename its letters $r,r-1,\dots,1$ in the order of their first appearance. Then \eqref{bd} holds. If $ijij$ occurred with $i<j$, then a letter $j$ would come before all letters $i$, and we would have $jijij$. So $u$ is counted by $A_{r,L}$, where $L$ is its length. A longest sequence uses all $r$ letters, since otherwise a new letter could be appended. This gives $A_{r,\lambda_3(r)}>0$. For the other lengths, consider the prefixes of a longest sequence. The excess of the length over the number of distinct letters starts at $0$, ends at $\lambda_3(r)-r$ and grows by $0$ or $1$ in each step. Given $r\le L\le\lambda_3(r)$, take a prefix with excess $L-r$ and append the missing letters, each once. A letter that occurs only once is in no alternating subsequence of length five, so the new word is again a Davenport--Schinzel sequence of order three. It has length $L$ and uses all letters, so after renaming it shows $A_{r,L}>0$.
\end{proof}

\section{Algebraic independence: proof of Theorem \ref{alg}}\label{salg}
\begin{proposition}\label{crit}
Let $K$ be a field of characteristic $0$ and $U=\sum_{k\ge0}f_k(z)q^k$ with nonzero $f_k\in K[z]$ of degree $d_k$. Assume
\[ \frac{d_k}k\to\infty\qquad\text{and}\qquad d_k\le k^{1+o(1)} . \]
Then the series $\partial_z^i\partial_q^jU$, $i,j\ge0$, are algebraically independent over $K(z,q)$.
\end{proposition}
\begin{proof}
Put $E=z\partial_z$ and $T=q\partial_q$. For fixed $m$ the series $E^iT^jU$, $i,j\le m$, and $\partial_z^i\partial_q^jU$, $i,j\le m$, are related by an invertible triangular matrix over $K(z,q)$, so we may work with $Y_{ij}=E^iT^jU$. Suppose they are dependent. Choose a nonzero polynomial $P$ in finitely many variables $Z_{ij}$ with coefficients in $K[z,q]$ and with $P(Y)=0$, of least possible degree $b$ in the $Z_{ij}$. Then $b\ge1$, some partial derivative $P_{ij}=\partial P/\partial Z_{ij}$ is not zero, and for every nonzero $P_{ij}$ we have $P_{ij}(Y)\neq0$ by the choice of $b$. Let $h$ be the least order in $q$ of the nonzero series $P_{ij}(Y)$, and let $p_{ij}\in K[z]$ be the coefficient of $q^h$ in $P_{ij}(Y)$. Not all $p_{ij}$ are zero.

Let $N>h$, $G=\sum_{k<N}f_kq^k$ and $Y^G_{ij}=E^iT^jG$. Expand $P(Y)$ at $Y^G$. The differences $Y_{ij}-Y^G_{ij}$ have order at least $N$ in $q$, so terms with two of them have order at least $2N>N+h$. Moreover $P_{ij}(Y^G)$ and $P_{ij}(Y)$ agree up to $q^h$. The coefficient of $q^{N+h}$ in $P(Y)=0$ is therefore
\begin{equation}\label{lin} \sum_{i,j}p_{ij}\,N^jE^if_N=-[q^{N+h}]\,P(Y^G). \end{equation}

\emph{Left side.} Let $e=\max\deg p_{ij}$ and let $c_{ij}$ be the coefficient of $z^e$ in $p_{ij}$. The coefficient of $z^{d_N+e}$ on the left is the leading coefficient of $f_N$ times $H(d_N,N)$, where $H(X,Y)=\sum c_{ij}X^iY^j\ne0$. We claim that $H(d_N,N)\neq0$ for all large $N$. We may assume that $c_{ij}\in\Q$. Otherwise choose a $\Q$-linear map $\varphi:K\to\Q$ that does not vanish at all $c_{ij}$ and replace $c_{ij}$ by $\varphi(c_{ij})$. As $d_N$ and $N$ are integers, $H(d_N,N)=0$ would imply the same for the new polynomial. Let $g$ be the total degree of $H$, let $i_*$ be the largest $i$ with $c_{i,g-i}\ne0$, and let $y=d_N/N$. Divide $H(d_N,N)$ by $N^gy^{i_*}$. The term of $(i_*,g-i_*)$ gives a nonzero constant. The other terms of degree $g$ tend to $0$ because $y\to\infty$. A term of lower degree is $O(N^{-1}y^{g})$, which tends to $0$ because $y=N^{o(1)}$. So for large $N$ the left side of \eqref{lin} has degree $d_N+e\ge d_N$ in $z$.

\emph{Right side.} Let $s=h+1$, let $D$ be the largest $z$-degree of a coefficient of $P$, and let $B=\max_{k\le s}d_k$. Since $d_k/(k-s)$ is unbounded, there are arbitrarily large $N>s$ for which
\[ R=\frac{d_N}{N-s}\ge\frac{d_k}{k-s}\quad(s<k<N), \]
and $R$ is then arbitrarily large. The operators $E$ and $T$ do not raise degrees. So the right side of \eqref{lin} is a sum of terms of degree at most $D+\sum_l d_{k_l}$, where $k_1,k_2,\dots$ are at most $b$ indices, all smaller than $N$, with sum at most $N+h$. The indices $k_l\le s$ contribute at most $bB$. The others contribute at most $R\sum(k_l-s)$, summed over $k_l>s$. This last sum is at most $N-s-1$: with no such index because $N>s$, with one because $k_l\le N-1$, with two or more because it is at most $N+h-2s=N-s-1$. So the right side has degree at most $D+bB+R(N-s-1)=D+bB+d_N-R$.

Together $R\le D+bB$ for arbitrarily large $R$, a contradiction.
\end{proof}

The bound $d_k\le k^{1+o(1)}$ is needed only for mixed derivatives. If $P$ contains only the variables $Z_{i0}$, or only the $Z_{0j}$, then $H$ is a nonzero polynomial in one variable, and $H(d_N,N)\ne0$ for large $N$ because $d_N$ and $N$ tend to infinity. So if only $d_k/k\to\infty$ is assumed, the derivatives of $U$ in $z$ alone are still algebraically independent over $K(z,q)$, and so are those in $q$ alone. The series $\sum_kz^{k^2}q^k$ is an example.

\begin{proof}[Proof of Theorem \ref{alg}]
(a) Let $z=x/(1-x)$. By Theorem \ref{deg} and $\sum_n\binom{n-1}{L-1}x^n=z^L$,
\[ F=\sum_{k\ge0}f_k(z)q^k,\qquad f_k=\sum_LA_{k+1,L}z^L,\qquad \deg f_k=\lambda_3(k+1). \]
By \eqref{l3} the hypotheses of Proposition \ref{crit} hold. (The upper bound $\lambda_3(r)=O(r\log r)$ is enough here.) Since $\C(x)=\C(z)$ and $\partial_x=(1+z)^2\partial_z$, the derivatives $\partial_x^i\partial_q^jF$ with $i,j\le m$ are obtained from $\partial_z^i\partial_q^jF$, $i,j\le m$, by an invertible triangular matrix over $\C(z)$, and (a) follows.

(b) Let $q_0$ be transcendental and suppose that the series $(\partial_x^i\partial_q^jF)(x,q_0)$ are algebraically dependent over $\C(x)$. Then there is a finite set $S$ of pairs $(e,\beta)$ such that the series
\[ G_{e,\beta}(x,q)=x^e\prod_{i,j}(\partial_x^i\partial_q^jF)^{\beta_{ij}}\in\Z[q][[x]],\qquad(e,\beta)\in S, \]
are linearly dependent over $\C$ after $q=q_0$. By (a) they are linearly independent over $\C(q)$. Hence the matrix of their coefficients of $x^n$, $n\ge0$, which has entries in $\Z[q]$, has rank $|S|$, and some $|S|\times|S|$ minor is a nonzero element of $\Z[q]$. It vanishes at $q=q_0$, so $q_0$ is algebraic, a contradiction.

(c) Exchange the roles of $x$ and $q$ in the proof of (b). The coefficients are now in $\Q[x,(1-x)^{-1}]$, and a nonzero element of this ring does not vanish at a transcendental number.
\end{proof}
The proof shows a little more. Bound the order of the equation for $F(x,q_0)$, its degree and the degrees in $x$ of its coefficients. Then $S$ lies in a fixed finite set, and there are only finitely many exceptional $q_0$, all of them algebraic.

\begin{proof}[Proof for Remark \ref{part}]
Contracting constant blocks as in Section 2, the coefficient of $t^r$ in $R_s$ is $\sum_LD_{r,L}z^L$ with $z=x/(1-x)$, where $D_{r,L}$ is the number of Davenport--Schinzel sequences of order $s$ and length $L$ with exactly $r$ letters, up to renaming. Its degree is $\lambda_s(r)$. For $s\ge3$ we have $\lambda_s\ge\lambda_3$, so $\lambda_s(r)/r\to\infty$, and $\lambda_s(r)\le r^{1+o(1)}$ \cite[Theorem 1.2]{Pet}. Proposition \ref{crit} applies to $R_s/t$ for the part $r\ge1$, and the constant $1$ for the empty partition and the factor $t$ change nothing. For $s=1$ every letter occurs once in a reduced word, so $R_1$ is a geometric series in $tz$.
\end{proof}

\section{Growth: proof of Theorem \ref{growth}}
\emph{Lower bound.} If $\pi$ contains $\pat$ at $i,j$, then $\pi_i<\pi_j<\pi_{j+1}$ with $i<j$. So every permutation without a pattern $1\text{-}23$ avoids $\pat$, and there are $B_n$ of those, the Bell number \cite{Cla}. Let $n\ge3$ and $m=\lceil n/\log n\rceil\le n$. Then $B_n\ge m^{n-m}$, since $1,\dots,m$ can be put into different blocks and the other elements distributed freely. As $m^m=e^{O(n)}$, this is at least $(cn/\log n)^n$. A smaller $c$ covers $n=2$.

\emph{Upper bound.} Let $n$ be large. We count the avoiders with exactly $M-1$ ascents, $1\le M\le n$, and call their number $e_M$. Such a $\pi$ has $M$ maximal decreasing runs $D_1,\dots,D_M$, and it is determined by the map $f:[n]\to[M]$ that sends each value to the index of its run. So $e_M\le M^n$, which is enough if $M\le n/\log n$. Let now $M>n/\log n$. Put
\[ s=\lfloor n^{1/4}\rfloor,\qquad \ell=\lfloor n/s\rfloor+1\le\frac{2n}s,\qquad t=\lfloor M/2\rfloor\ge s . \]
For $1\le i\le t$ let $a_i=\min D_{2i-1}$ and $b_i=\max D_{2i}$. These are the two entries of the ascent between the two runs, so $a_i<b_i$. For $i<j$ the two ascents occupy disjoint pairs of positions, in this order. As $\pi$ avoids $\pat$,
\begin{equation}\label{no} \text{there are no }i<j\le t\text{ with }a_i<a_j<b_i<b_j. \end{equation}
Cut $[n]$ into $s$ consecutive intervals $J_1,\dots,J_s$ of length at most $\ell$, and cut $\{1,\dots,t\}$ into $s$ consecutive groups $I_1,\dots,I_s$ of size at most $\lceil t/s\rceil\le2t/s$. For $i\in I_\tau$ with $a_i\in J_p$ and $b_i\in J_{p'}$ we call $(\tau,p,p')$ the cell of $i$. Here $p\le p'$. Let $O$ be the set of the cells that occur. By \eqref{no}
\begin{equation}\label{cells} O\text{ does not contain }(\tau_1,p_1,p_1')\text{ and }(\tau_2,p_2,p_2')\text{ with }\tau_1<\tau_2,\ p_1<p_2<p_1'<p_2'. \end{equation}

\begin{lemma}\label{few}
Let $s\ge1$. Every set $O\subset\{(\tau,p,p'):1\le\tau\le s,\ 1\le p\le p'\le s\}$ with \eqref{cells} has at most $2s^2(3+\log s)$ elements.
\end{lemma}
\begin{proof}
Divide the cells into lines $\{(\tau+d,p+d,p'+d)\}$. The number $g=p'-p$ is constant on a line. Two cells of $O$ on the same line that differ by $d\ge1$ satisfy $d\ge g$, by \eqref{cells}. A line has at most $s$ cells, so for $g\ge1$ it has at most $1+s/g$ cells in $O$. There are at most $2s$ lines with given $g$, since the first cell of a line has $\tau=1$ or $p=1$. So
\[ |O|\le2s\cdot s+\sum_{g=1}^{s-1}2s\Bigl(1+\frac sg\Bigr)\le2s^2+2s^2+2s^2(1+\log s). \qedhere \]
\end{proof}

Fix $O$. How many $f$ are there for which every $i\le t$ has its cell in $O$? First choose the intervals of $a_i$ and $b_i$ for all $i\le t$. For $i\in I_\tau$ there are $y_i=|\{(p,p'):(\tau,p,p')\in O\}|$ choices, and $\sum_iy_i\le\frac{2t}s|O|\le4st(3+\log s)$. By the inequality of the means the number of all choices is at most $(4s(3+\log s))^t$. Then choose the values $a_i$ and $b_i$ in their intervals, in at most $\ell^{2t}\le(2n/s)^{2t}$ ways. They belong to $2t$ different runs. So $f$ is now known at $2t$ different values, and there are at most $M^{n-2t}$ ways to complete it. The number of sets $O$ is at most $2^{s^3}\le2^n$. Hence
\begin{equation}\label{em} e_M\le2^n\,M^n\Bigl(\frac{16(3+\log s)}s\cdot\frac{n^2}{M^2}\Bigr)^t . \end{equation}
Since $n/M<\log n$ and $s\ge\frac12n^{1/4}$, the number in brackets is at most $n^{-1/8}$ for large $n$. As $t\ge M/3$, we get with $M=yn/\log n$
\[ e_M\le2^n\,M^n\,n^{-M/24}=\Bigl(\frac{2n}{\log n}\Bigr)^n\bigl(y\,e^{-y/24}\bigr)^n\le\Bigl(\frac{18\,n}{\log n}\Bigr)^n. \]
Summing over the $n$ values of $M$ gives the upper bound for large $n$, and a larger constant covers the remaining $n$.\qed

\begin{proof}[Proof of Corollary \ref{dfin}]
Let $P_n=\sum_ka_{n,k}q_0^k$. It lies between $\min(1,q_0)^na_n$ and $\max(1,q_0)^na_n$, so by Theorem \ref{growth} $(c_1n/\log n)^n\le P_n\le(C_1n/\log n)^n$ for $n\ge2$. Suppose that $\sum P_nx^n$ is D-finite. Then $(P_n)$ satisfies a linear recurrence with polynomial coefficients. So does $P_n/n!$, and $\phi(t)=\sum P_nt^n/n!$ is D-finite too. It is an entire function, because $(P_n/n!)^{1/n}\to0$. Write the linear differential equation for $\phi$ as a first order system $Y'=AY$ with a matrix $A$ of rational functions. For $|t|\ge r_0$ we have $\|A(t)\|\le C_2|t|^{\kappa-1}$ with some $\kappa\ge1$. Integration along rays gives $|\phi(t)|\le e^{C_3|t|^\kappa}$ for large $|t|$. By Cauchy's estimate on the circle $|t|=n^{1/\kappa}$, $P_n/n!\le e^{C_3n}n^{-n/\kappa}$ for large $n$. But $P_n/n!\ge(c_1/\log n)^n$, a contradiction.
\end{proof}

\section{Computations}
The numbers $A_{r,L}$, starting with $L=r$, are
\[ \begin{array}{c|c|l} r&\lambda_3(r)&A_{r,r},\dots,A_{r,\lambda_3(r)}\\\hline
1&1&1\\ 2&4&1,2,1\\ 3&8&1,8,19,19,8,1\\ 4&12&1,22,132,360,531,450,218,56,6\\
5&17&1,52,642,3530,10853,20771,26103,22007,12391,4497,961,95,1 \end{array} \]
For example $a_{n,1}=\binom{n+1}3$. They were computed with a transfer over the states of all pairs of letters, up to $r=7$, where the degree $\lambda_3(7)-1$ is $26$. The polynomials agree with a direct count of the permutations for all $n\le15$ and $k\le6$. The total for $n=15$ is $a_{15}=80064524931$. From $n=2$ to $15$ the quotient $(a_n/B_n)^{1/n}$ grows slowly from $1$ to $1.311$. By \cite{He2} it tends to $2$. The programs are in the repository named in Section \ref{lean}. With the known values of $\lambda_3$ \cite{OEIS} the degrees for $k=0,\dots,10$ are $0,3,7,11,16,21,26,31,36,41,46$.

\section{Formal proof}\label{lean}
Theorem \ref{deg}, Theorem \ref{alg}(a), for every field of characteristic $0$, and Theorem \ref{growth} are proved in Lean 4 with Mathlib. The files are at \url{https://github.com/ZackaryLoevseth/ds-permutations-lean}. The proofs start from the definitions of the pattern, of descents and of Davenport--Schinzel sequences and assume nothing else, so they do not use \eqref{l3}. They contain a proof that $\lambda_3(r)/r\to\infty$ and that $\lambda_3(r)=O(r\log r)$, which is all that Proposition \ref{crit} needs. Theorem \ref{alg}(b) and (c), Corollary \ref{dfin}, Remark \ref{part}, the formula \eqref{l3} and the statements for $\patb$ are not in Lean.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found Theorem \ref{deg} and Theorem \ref{alg}(a) with their first proofs. Anthropic's Claude found Theorem \ref{alg}(b) for $F$ itself, Theorem \ref{alg}(c), Corollary \ref{dfin}, Remark \ref{part} and the proof of Theorem \ref{growth} given here, and wrote the Lean proofs, the programs and this text. Google's Gemini then reviewed the proofs of the theorems and of Corollary \ref{dfin} and compared the Lean statements with the text. The copies it was given had five deliberate errors, and it found all five. Its review also gave Theorem \ref{alg}(b) for the mixed derivatives and the remark after Proposition \ref{crit}, and it corrected the remark on exceptional $q_0$.

\end{document}